\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Selection bias under information constraints]{Mutual information bounds for selection bias with prescribed score and choice marginals}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Mutual information bounds for selection bias with prescribed score and choice marginals},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
Given the marginal means of bounded scores, the frequencies with which they are selected and the mutual information used in selecting, we determine the sharp worst-case expected score. An acyclic flow with $O(nK^2)$ arcs gives a two-sided interval of width at most $\sqrt{\log(1+(n-1)/K)/2}$. Every lower bound comes from an implementable joint law. For equal means and uniform selection, two adjacent success counts give the sharp answer at every information budget. For unequal selection frequencies even deciding equality in the binary divergence bound contains the partition problem. At small budgets a third-order expansion in the square root of information reduces to two linear programs and a concave quadratic maximization. The leading term is governed by the least variance of a weighted sum over couplings of the scores.
\end{abstract}
\maketitle

\section{The extremal experiment}
Let $X=(X_1,\ldots,X_n)$ have entries in $[0,1]$ with $\E X_i=p_i$. A data-dependent choice $J$ has law $\pi$, with zero-probability choices discarded. No independence assumptions are made. In nats put
\[
 F(B)=\sup\{\E X_J:\ I(J;X)\le B,\ \E X=p,\ \mathcal L(J)=\pi\},
 \qquad m=\sum_i\pi_i p_i .
\]
The worst upward selection bias is $F(B)-m$. Applying the same procedure to $1-X$ gives the downward bias. If a more detailed transcript determines $X$, a bound on the information between the choice and transcript suffices by data processing.

Information usage controls selection bias in the framework of Russo and Zou \cite{RZ}. Binary information comparisons also play a role in generalization bounds \cite{D}. We ask for the attainable frontier at fixed selection frequencies over all dependence structures. The scalar divergence bound can be strict for combinatorial reasons.

\begin{lemma}\label{binary}
The supremum is attained with binary scores. For $0<m<1$,
\[
 d(F(B)\Vert m)\le B,\qquad
 d(u\Vert v)=u\log(u/v)+(1-u)\log((1-u)/(1-v)).
\]
\end{lemma}
\begin{proof}
Round coordinates conditionally to Bernoulli variables of means $X_i$, using independent coins given $X$ and independently of $J$ given $X$. This preserves the selected expectation and reduces information. The resulting finite problem is compact. Compare the joint law with $\pi\otimes P_X$ on the event $X_J=1$.
\end{proof}

\begin{theorem}\label{partition}
Assume $p_i=1/2$ for every $i$. For any $1/2<u\le1$, the point $(B,F(B))=(d(u\Vert1/2),u)$ lies on the frontier if and only if a subset has $\pi$-mass $1/2$. More generally, if all $p_i=p\in(0,1)$, equality at any one $p<u\le1$ holds precisely when $p\mathbf1$ belongs to the convex hull of indicators of subsets of $\pi$-mass $p$. In that case equality holds for every such $u$.
\end{theorem}
\begin{proof}
Equality in binary data processing requires the density of the joint law with respect to the product to be $u/p$ on success and $(1-u)/(1-p)$ on failure. For each realized success set $A$, the conditional distribution of $J$ thus normalizes precisely when $\pi(A)=p$. The coordinate means give the convex hull condition. Conversely choose a law of $A$ realizing that condition and multiply the two parts of $\pi$ by the indicated factors. Averaging restores $\pi$, proving sufficiency. At $p=1/2$ a set and its complement give the required mixture.
\end{proof}

Normalizing positive integer weights shows that deciding $F(\log 2)=1$ contains PARTITION \cite{GJ}. We next compute the entire curve in a symmetric case and then give an additive approximation for all $p,\pi$.

\section{The frontier for uniform selection}
Let $\pi_i=1/n$ and $p_i=p$. Let $M$ be supported on $\lfloor np\rfloor,\lceil np\rceil$ with mean $np$. For $t\ge0$ set
\[
 A(t)=\E\log(1+(e^t-1)M/n),\quad
 u(t)=A'(t),\quad b(t)=t u(t)-A(t).
\]
\begin{theorem}\label{symmetric}
One has $F(b(t))=u(t)$ and $F(B)=\PP(M>0)$ for $B\ge b(\infty)$, where $b(\infty)=\E[\ind_{\{M>0\}}\log(n/M)]$ with the zero term omitted. If $M$ has positive probability in $(0,n)$, $b$ increases strictly to this endpoint. A single joint law of scores works at all budgets.
\end{theorem}
\begin{proof}
With success set $A$ and conditional choice vector $v$, Gibbs' inequality gives
\[
 t\,v(A)-D(v\Vert\pi)\le\log(1+(e^t-1)|A|/n).
\]
The right side is concave in the integer count, so its expectation is bounded by $A(t)$ by linear interpolation at adjacent integers. For equality choose a uniform subset of size $M$, then weight each successful index by $e^t$ and each other index by one before normalizing. Symmetry preserves the selection frequencies. Conditional success is the derivative of the logarithm, and the information is $b(t)$. This proves the result for $t>0$ and independence gives the initial point. Differentiation gives $b'(t)=tA''(t)$, positive for $t>0$ in the specified case. In the limit choose uniformly within the success set when nonempty. Its success probability $\min(1,np)$ is the union bound.
\end{proof}

For example with three scores of mean one half, uniform selection forces the counts one and two in this construction. The cost of perfect selection is $(\log3+\log(3/2))/2$, strictly above $\log2$.

\section{An approximation preserving both marginals}

Use paths in a layered graph with states $(i,a)$, $0\le i\le n$, $0\le a\le K$. At step $i$ an arc goes from $(i-1,a)$ to $(i,a+j)$ with choices $0\le j\le K-a$ and $x\in\{0,1\}$. Keep only paths from $(0,0)$ to $(n,K)$. Put $h=j/K$. Each arc records four numbers
\[
            x,\quad h,\quad xh,\quad h\log(h/\pi_i)
\]
with zero cost for $h=0$. Among unit flows constrain the first two layer totals to $p_i,\pi_i$, respectively. Bound the fourth total over all layers by $B+\delta$, where $\delta=\log(1+(n-1)/K)$. Maximize the third total over all layers and call the value $U_K$.

\begin{theorem}\label{flow}
If $B+\delta>0$, then
\[
 m+\frac B{B+\delta}(U_K-m)
       \ \le\ F(B)\ \le\ U_K .
\]
The width is at most $\delta/\sqrt{2(B+\delta)}$. Both endpoints use a single linear program with $O(nK^2)$ arcs. A decomposition of an optimal flow furnishes scores and a choice rule attaining the lower bound.
\end{theorem}
\begin{proof}
Start with an optimal binary law. Given its success pattern $x$, let $v$ be its conditional choice distribution. Draw $K$ independent indices of law $v$ and form their empirical vector $h$. This gives a path with the required mean constraints and reward in expectation. Its mean information cost exceeds $I(J;X)$ by $\E D(h\Vert v)$ \cite[Prop.~1]{Pan}. Conditional on $v$,
\[
 \E D(h\Vert v)
 \le\log\E\sum_{i:v_i>0} h_i^2/v_i
 =\log(1+(|\supp v|-1)/K).
\]
Apply Jensen first with weights $h_i$ and then over the draws. This proves feasibility and the upper bound.

Conversely decompose a unit flow into paths by successively extracting the minimum positive flow on a source-to-sink path. Sample a path and then choose $J$ with probabilities $h_i$ recorded on it. The choice law is $\pi$, the reward is the flow reward, and information with the path equals the fourth total. Discarding auxiliary path data only decreases information with the reported binary scores. With probability $\delta/(B+\delta)$ replace the choice by an independent draw from $\pi$. This independent switch preserves both marginals and lowers information to at most $B$, proving the lower bound. Finally Lemma~\ref{binary} and Pinsker's inequality at budget $B+\delta$ give $U_K-m\le\sqrt{(B+\delta)/2}$. Constant scores follow directly.
\end{proof}

\begin{corollary}\label{approx}
For $K\ge(n-1)/(2\epsilon^2)$ the width is at most $\epsilon$ uniformly in the budget. For rational $p,\pi,B$ round the logarithmic costs down with total error at most $\xi$ on each path. Use an upper approximation to $\delta$ within $\xi$ on the right hand side. The same bounds hold with $\delta$ increased by $2\xi$ in the lower endpoint and width formula.
\end{corollary}
\begin{proof}
Use $\log(1+x)\le x$. The relaxation retains every rounded feasible construction. Every returned path mixture costs at most $B+\delta+2\xi$ before numerical rounding, so the independent switch still applies with the increased allowance.
\end{proof}

The same graph works for arbitrary finite score marginals by replacing each binary choice on an arc by the possible scores and enforcing their probabilities at each layer. The proof preserves the whole score vector in the upper construction. The width bound follows by applying total variation to the bounded reward. This permits a known validation histogram for each candidate and arbitrary dependence between their validation results.

\section{Small information budgets and minimum variance coupling}

Suppose each score has a specified finite law on $[0,1]$, and use $F$ for the corresponding frontier. To treat the original problem use Bernoulli laws by Lemma~\ref{binary}. Let $Q$ range over joint laws with the specified one-dimensional marginals. In the formulas below all expectations are under $Q\otimes\pi$ on $(X,J)$. Define
\[
 h=X_J-p_J-\sum_i\pi_i(X_i-p_i),\qquad
 \mathcal P g=g-\E[g\mid J]-\E[g\mid X]+\E g .
\]
Both conditional means of $h$ vanish. Put
\[
 V=\E h^2,\qquad K=\E h^3,\qquad
 A=\tfrac18\E(\mathcal P h^2)^2-\tfrac1{12}\E h^4 .
\]
Successively maximize $V$, then $K$ among the first maximizers, then $A$ among the survivors. Denote the resulting triple by $(v,k,a)$.

\begin{theorem}\label{third}
If $v=0$, then $F(B)=m$ for all budgets. Otherwise set $b=\sqrt{2B/v}$. As $B\downarrow0$,
\[
 F(B)=m+vb+\frac{k}{6}b^2+
             \left(a-\frac{k^2}{18v}\right)b^3+o(b^3).
\]
The first two optimizations are linear programs and the third maximizes a concave quadratic on their common optimal face. In particular
\[
 v=\sum_i\pi_i\Var X_i-\min_Q\Var_Q\Big(\sum_i\pi_i X_i\Big).
\]
One joint score law and a quadratic perturbation of its independent choice rule attain all three displayed orders.
\end{theorem}

Small relative entropy expansions have been studied in sensitivity analysis, for instance by Lam \cite{L}. Here the choice law and all score marginals must remain fixed, and even the reference law $Q$ in the expansion is a decision variable. The projection at second order ensures both marginal constraints.

\begin{proof}
For a fixed $Q$ write $1+Y$ for the density of the joint experiment relative to $Q\otimes\pi$. The two conditional means of $Y$ vanish, and conversely these conditions and $Y\ge-1$ suffice. The reward gain is $\E hY$ and the information is $\E\ell(Y)$ for $\ell(y)=(1+y)\log(1+y)-y$. This proves the zero case. Under independence $\mathcal P$ is the orthogonal projection onto functions with both conditional means zero. In particular
\[
 \E(\mathcal P h^2)^2=\E h^4-\E(\E[h^2\mid J])^2
                     -\E(\E[h^2\mid X])^2+V^2 .
\]
On the face $V=v$ this gives the claimed concavity, since $\pi$ is fixed, $h$ does not depend on $Q$, and $\E[h^2\mid J]$ is linear in $Q$. The variance formula follows by conditioning on $X$.

For $t>0$ put $u=\mathcal P h^2$, $z=th-t^2(h^2-u)/2$. Since $\E zY=t\E hY$, the convex conjugate of $\ell$ gives
\begin{align*}
 t\E hY-\E\ell(Y)&\le\E(e^z-1-z)\\
 &=Vt^2/2+Kt^3/6+At^4+O(t^5).
\end{align*}
Indeed $h$ is orthogonal to $h^2-u$ and $\E h^2(h^2-u)=\E(h^2-u)^2$. The remainder is uniform since the conditional averages are bounded independently of the atom probabilities.

Maximizing the right hand side replaces the three coefficients by $v,k,a$ with error $o(t^4)$. To see this, maximize the displayed polynomial on the coupling polytope. For small positive $t$, the linear part $V/2+tK/6$ is maximized on the common face by finiteness of the vertex set. After division by $t^2$, comparison with an optimizer there shows that the linear loss is $O(t^2)$. Each vertex outside the face has loss at least a fixed positive multiple of $t$ for small $t$, so every accumulation point of maximizers lies in the face. Continuity of $A$ proves the assertion. Divide by $t$, add $B/t$ and take $t=b-kb^2/(3v)$ to get the upper expansion.

For the lower bound fix a law attaining $(v,k,a)$ and take $Y=th+t^2u/2$. This is feasible for sufficiently small $t$ and gives
\[
 \E hY=vt+kt^2/2,\qquad
 \E\ell(Y)=vt^2/2+kt^3/3-at^4+O(t^5).
\]
Solve the second equation for positive $t$ at cost $B$. The derivative is $vt+O(t^2)$ and substitution gives
\[
 t=b-\frac{k}{3v}b^2+
     \left(\frac av+\frac{5k^2}{18v^2}\right)b^3+O(b^4).
\]
Insertion into the reward gives the stated coefficients.
\end{proof}

\begin{corollary}\label{discrepancy}
For binary scores with all $p_i=1/2$, let $d=\min_S|\pi(S)-1/2|$. Then $v=1/4-d^2$ and $k=0$.
\end{corollary}
\begin{proof}
Every success set has squared discrepancy at least $d^2$. A minimizing set and its complement with equal weights attain it. Every coupling attaining the variance optimum has $\pi(S)\in\{1/2-d,1/2+d\}$ with mean $1/2$. The conditional third centered moment of a Bernoulli variable changes sign under complementation, giving zero.
\end{proof}

\end{document}